\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts,mathrsfs}}
\usepackage{microtype}
\usepackage{balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Entropy minima under Gaussian response constraints},pdfauthor={Mark Gladden},pdfsubject={Constrained diffusion entropy and mobility regularity}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\diag}{diag}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\cR}{\mathcal R}
\newcommand{\cV}{\mathcal V}
\newcommand{\cA}{\mathcal A}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pending}[1]{\par\noindent\colorbox{yellow!45}{\parbox{\dimexpr\columnwidth-2\fboxsep\relax}{\small #1}}\par}
\title{Entropy minima under Gaussian response constraints}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A stationary Gaussian density and complete first-order coordinate-conjugate density response need not identify a diffusion's mobility. We minimize the inverse-mobility cost of a fixed rotational current after radial controls impose $Dx=\gamma x$ and $\diver D=0$. In four dimensions, with two rotation planes, positive mobility floor $\gamma e$ ($0<e<1$) and frequency ratio $0\le\rho\le1$, an explicit angular tensor is globally minimizing exactly when $e\ge\tfrac12$ or $\rho\ge3(1-e)/(3-2e)$. In the complementary region a uniformly feasible, compactly supported angular variation strictly lowers its cost; the true optimum remains open. A weak angular reduction and an integrated inverse-matrix certificate prove the result for arbitrary measurable feasible tensors without endpoint trace assumptions. In the exactness region no continuous tensor attains this minimum. For every positive global operator-norm Lipschitz budget $H$, however, the minimum is attained and equals the smooth-class infimum at that budget. For fixed parameters in the exactness region, the excess over the measurable minimum is $W^2\gamma^5H^{-6}\{C(e,\rho)+o(1)\}$ as $H\to\infty$. The cell coefficient is positive, finite and attained, but is not evaluated. For regular diffusions the objective is the all-even path-relative-entropy rate under covariance $2D\,dt$; its interpretation does not extend to arbitrary controls or microscopic implementation costs.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}
How much stationary dissipation is compatible with a specified set of density and response measurements? Even when the observed coordinates form the whole Markov state, the measured statistics need not identify its state-dependent mobility. This leaves a constrained inverse problem rather than a unique entropy estimate. We solve one such problem for two rotation planes and determine the cost of requiring that the mobility vary at a bounded spatial rate.

The admissible tensors, after division by the damping rate, form a radially calibrated subset of Gaussian \mbox{Stein kernels}. Matrix-valued metric optimization is therefore a direct precedent: Cui, Tong and Zahm~\cite{cui_tong_zahm_2404.02554v2}, problem~(7) and \mbox{Theorems}~2.1 and 3.2, minimize a Poincar\'e constant under a mean-trace budget and connect optimal metrics to Stein kernels and linear-drift dynamics. Brenier's proceedings contribution, joint with Geshkovski~\cite{brenier_geshkovski_ems_2026}, pp.~835--837, treats a shared symmetric divergence-free tensor in finite-time collective diffusion on a torus. Here the stationary density and rotational current are fixed, the tensor has a positive pointwise floor and prescribed radial action, and the objective is an inverse-mobility quadratic form.

Our main results concern this particular optimization problem. Theorem~\ref{thm:exact} identifies the exact parameter region for an explicit angular minimizer and proves strict feasible descent outside it. Theorem~\ref{thm:cell} gives the leading cost of imposing a global Lipschitz bound. Their proof depends on a radius-wise certificate and a constraint-preserving repair at the origin; convexity, weak calculus, smoothing and compactness are standard tools.

A concrete precursor to the observation question is the shared angular-noise diffusion
\begin{equation}\label{eq:clock}
\begin{aligned}
\dd X={}&(-\gamma X+\omega JX)\dd t+\sqrt{2\varepsilon}\dd B_t\\
&+\sqrt{2(\gamma-\varepsilon)}JX\dd\beta_t,
\end{aligned}
\end{equation}
where $J^T=-J$, $J^2=-I$, $0<\varepsilon<\gamma$, and $B,\beta$ are independent Brownian motions. It has stationary law $N(0,I_n)$ and the coordinate covariance and first-order conjugate-force density response of the Ornstein--Uhlenbeck (OU) process with diffusion $\gamma I_n$. Its mobility is
\begin{equation}\label{eq:clockmob}
D=\varepsilon I_n+(\gamma-\varepsilon)(Jx)(Jx)^T.
\end{equation}
In dimension two this is exactly the Gaussian Stein kernel in Mijoule, Rai\v c, Reinert and Swan~\cite{mijoule_raic_reinert_swan_2101.05079v2}, equation~(41), multiplied by $\gamma$: set their parameter $\delta=2-1/e$, $e=\varepsilon/\gamma$, and use $|x|^2I_2-xx^T=(J_2x)(J_2x)^T$. This identifies the planar tensor with an established Gaussian Stein kernel.

The observed path-entropy rate of \eqref{eq:clock} is $\omega^2\E[S/(\varepsilon+(\gamma-\varepsilon)S)]$, $S\sim\chi_n^2$, whereas the covariance-matched OU rate is $n\omega^2/\gamma$. Gaussian snapshots here are not Gaussian paths. Common-noise oscillator models are established~\cite{clock_nakao_2007_prl}; exponential correlations of generator eigenfunctions and their response formulas are also established~\cite{clock_perez_cervera_2303.03198}. Equation~\eqref{eq:clock} illustrates the inverse question, but does not satisfy the stronger radial calibration used below: its radial action is $Dx=\varepsilon x$.

The general risks of entropy inference from restricted statistics have substantial precedents. Seara, Machta and Murrell~\cite{seara_machta_murrell_1911.10696v3} derive a spectral entropy formula for Gaussian paths; Gnesotto et al.~\cite{gnesotto_etal_nature_2020} discuss excess image modes, and Lucente et al.~\cite{lucente_etal_2205.08961v1} analyze incomplete observations. A recent anonymous, unrefereed manuscript gives covariance-only weak-dissipation constructions~\cite{anonymous_fixed_correlations_1.0.0}. We do not claim the broad failure of covariance-only identification as our contribution. The present question fixes the Gaussian density as well as stronger response observations, then asks for the constrained minimum under a positive mobility floor.

\section{Observations and the admissible class}\label{sec:class}
All coordinates are even under time reversal, $k_B=T=1$, and the It\^o covariance is $2D\dd t$. Write
\begin{equation}\label{eq:params}
\begin{gathered}
\pi=N(0,I_4),\qquad J_2=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\\
\Omega=W\diag(\rho J_2,J_2),\quad W,\gamma>0,\quad 0\le\rho\le1,\\
e=\varepsilon/\gamma\in(0,1),\quad g=1-e,\quad a=3g,\quad L=3-2e.
\end{gathered}
\end{equation}
The drift is $b(x)=(-\gamma I+\Omega)x$. A coordinate-conjugate energy perturbation $-f(t)^Tx$ changes drift by $Df(t)$, not by an independently prescribed additive force.

The standard density-source response formula~\cite{baiesi_maes_fdt_2013}, together with its justified zero-time value and right derivative, explains the observational constraints. For general $\Gamma=\Gamma^T>0$, put $A=-\Gamma+\Omega$ and $s=\pi^{-1}\diver(\pi D)$. The impulse source is $-f^Ts$ and the stationary weighted adjoint is
\begin{equation}\label{eq:adjoint}
\mathscr L^\dagger h=(2s-b)\cdot\nabla h+D:\nabla^2h.
\end{equation}
If the complete first-order impulse density is
\begin{equation}\label{eq:response}
\delta p_t(x)=\pi(x)x^Te^{At}\Gamma f
\end{equation}
for every $f$, source equality gives $s=-\Gamma x$, and its right derivative gives $\mathscr L^\dagger x=A^Tx$, hence $b=Ax$. These statements require the weak forward equation and integrability needed to test against compactly supported smooth functions, or a specified weighted generator domain for the linear sources. Coordinate means alone are insufficient. Appendix~\ref{app:observations} states the controlled observation class and the converse calculations.

With scalar damping, matching the coordinate density sources also on one common Gaussian $N(0,\lambda I)$ with $\lambda\ne1$ forces $Dx=\gamma x$ and $\diver D=0$. Such a density arises under a nontrivial radial stiffness protocol. These constraints also suffice for a larger class of radial controls. They motivate the following algebraic problem independently of any inference from finite data.

Let $\cR$ be the symmetric measurable, locally integrable matrix fields on $\R^4$ satisfying
\begin{equation}\label{eq:class}
\begin{gathered}
D\succeq\gamma eI,\qquad Dx=\gamma x\quad\text{a.e.},\\
\diver D=0\quad\text{in distributions}.
\end{gathered}
\end{equation}
Divergence is row-wise. Since $\nabla\pi=-x\pi$, these constraints imply $\diver(\pi D/\gamma)=-x\pi$: equivalently, $\E_\pi[(D/\gamma)\nabla\varphi]=\E_\pi[X\varphi]$ for compactly supported smooth scalar $\varphi$. This is the Gaussian Stein-kernel identity~\cite{mijoule_raic_reinert_swan_2101.05079v2,cui_tong_zahm_2404.02554v2}, supplemented here by the separate radial-action and divergence constraints. Local integrability makes the last condition in \eqref{eq:class} meaningful before boundedness is inferred. The product rule applied to $\diver(Dx)$ gives
\begin{equation}\label{eq:bounds}
\tr D=4\gamma,\qquad \gamma eI\preceq D\preceq\gamma LI.
\end{equation}
Indeed, $\gamma$ is the radial eigenvalue and the other three eigenvalues have sum $3\gamma$ and floor $\gamma e$.

Define the algebraic objective
\begin{equation}\label{eq:objective}
\sigma(D)=\E_\pi[(\Omega X)^TD(X)^{-1}(\Omega X)].
\end{equation}
Every integrand is bounded by $W^2|x|^2/(\gamma e)$. We do not assign a diffusion to every measurable member of $\cR$. The regular subclass consists of fields $D\in C_b^\infty(\R^4;\mathrm{Sym}_4)\cap\cR$, where $C_b^\infty$ means that every component and every spatial derivative of every order are bounded; the drift is fixed above. Uniform ellipticity makes their symmetric square roots globally Lipschitz; linear growth of the drift gives nonexplosion. The constraints give Gaussian stationarity and reversed drift $-\gamma x-\Omega x$. The stationary entropy formula of Da Costa and Pavliotis~\cite{da_costa_pavliotis_2212.05125v3}, Proposition~3.7 and Theorem~4.1, gives
\begin{equation}\label{eq:kl}
\sigma=\tfrac14\E[(b-b^R)^TD^{-1}(b-b^R)]
\end{equation}
as the path-relative-entropy rate. The positive floor and Gaussian stationary moments ensure the range and finite-energy conditions. Gaussian exponential moments on sufficiently short stationary intervals justify the Girsanov argument and finite-horizon concatenation. This is an observed all-even path cost, not the entropy of an unspecified bath or microscopic lift.

\section{An explicit angular minimum}\label{sec:minimum}
Write $x=r\theta$, $\theta=(\theta_1,\theta_2)\in S^3$, with each block in $\R^2$. Put $p=|\theta_1|^2$, $z=1-p$, $B=e+az$, $m=\rho p+z$, and let $U_\theta$ have the two embedded columns $J_2\theta_1,J_2\theta_2$. Define
\begin{equation}\label{eq:candidate}
\begin{aligned}
D_*(r\theta)&=\gamma F(\theta),\\
F(\theta)&=eI+g\theta\theta^T+aU_\theta C(p)U_\theta^T,\\
C(p)&=\begin{pmatrix}1&c(p)\\c(p)&1\end{pmatrix},\\
c(p)&=\min\left\{1,\rho\left(1+\frac{e}{az}\right)\right\}.
\end{aligned}
\end{equation}
For $\rho=0$ take $c=0$; at the axes use the ambient continuous extension away from the origin. The meridian coefficient is $e$, and its phase block is
\begin{equation}\label{eq:phase}
M_*(p)=\begin{pmatrix}e+ap&ac(p)\sqrt{pz}\\ac(p)\sqrt{pz}&e+az\end{pmatrix}.
\end{equation}
The branch is saturated when $a(1-\rho)z\le e\rho$. For $0<\rho<a/L$ the switch is
\begin{equation}\label{eq:switch}
p_0=1-\frac{e\rho}{a(1-\rho)}.
\end{equation}
Set $p_0=1$ at $\rho=0$ and $p_0=0$ for $\rho\ge a/L$. With $v_p=(\rho\sqrt p,\sqrt z)^T$,
\begin{equation}\label{eq:cost}
f_*(p):=v_p^TM_*^{-1}v_p=
\begin{cases}
\displaystyle\frac{z}{B},&p<p_0,\\[3pt]
\displaystyle\frac{\rho^2p+z}{e}-\frac{am^2}{eL},&p\ge p_0.
\end{cases}
\end{equation}
Values at isolated endpoints do not affect the integrals.

\begin{theorem}[Exactness and strict failure]\label{thm:exact}
The field $D_*$ belongs to $\cR$. Define
\begin{equation}\label{eq:region}
\cV=\{(e,\rho):\tfrac12\le e<1\}\cup
\{(e,\rho):0<e<\tfrac12,\ \rho\ge a/L\},
\end{equation}
with $0\le\rho\le1$ in both sets. On $\cV$ the minimum over $\cR$ is attained by $D_*$ and equals
\begin{equation}\label{eq:value}
I=\frac{4W^2}{\gamma}\int_0^1 f_*(p)\dd p.
\end{equation}
Its smooth subclass has the same infimum, but no continuous member of $\cR$ attains $I$. Outside $\cV$, the field $D_*$ is strictly suboptimal, including relative to regular smooth competitors. The true minimum there is not determined by this theorem.
\end{theorem}

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figure1_exactness_regions.pdf}
\caption{Exactness and strict-failure regions for the explicit field $D_*$. The full line $e=1/2$ is included in the exactness region. In the orange low-floor region the candidate is strictly suboptimal and the true optimizer remains open.}\label{fig:region}
\end{figure}

In the fully saturated case $\rho\ge a/L$, the integral simplifies to
\begin{equation}\label{eq:satvalue}
I=\frac{2W^2[1+\rho^2-2(1-e)\rho]}{\gamma eL}.
\end{equation}
For $\gamma=1$, $W=2$, $\rho=e=1/2$,
\begin{equation}\label{eq:benchmark}
I=\frac{226}{27}-\frac{32}{9}\log2\simeq5.9058470617,
\end{equation}
whereas the OU value is $10$. The bound $D\preceq2I$ gives the lower value $5$, but assigning the largest tangent eigenvalue pointwise along the unequal-frequency current fails the divergence constraint. It is not an admissible competing solution.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figure2_angular_cost.pdf}
\caption{Angular allocation at $e=\rho=1/2$, $\gamma=1$, $W=2$. (a) The phase correlation saturates at $p_0=2/3$. (b) Areas under the cost-density curves give $I\simeq5.90585$ for $D_*$, $10$ for feasible OU, and $5$ for the infeasible current-aligned pointwise bound. The factor $\E r^2=4$ is already included.}\label{fig:angular}
\end{figure}

\subsection{Feasibility and arbitrary competitors}
For $U_x=rU_\theta$, write the perturbation of $\gamma I$ in \eqref{eq:candidate} as
\begin{equation}\label{eq:numerator}
\frac{\gamma g}{r^2}\bigl(3U_xC(p)U_x^T+xx^T-r^2I\bigr).
\end{equation}
Products of rotational vector fields are classical tensor ingredients; see Heil, Moroianu and Semmelmann~\cite{heil_moroianu_semmelmann_2016jgp} for geometric background. The variable coefficient here still requires a direct constraint check. The numerator annihilates $x$. Each phase vector annihilates $p$, so differentiating the variable off-diagonal coefficient adds no divergence. The other identities are $\diver(U_xCU_x^T)=-x$, $\diver(xx^T)=5x$ and $\diver(r^2I)=2x$. Thus \eqref{eq:numerator} has zero divergence away from the origin. Its boundedness gives an origin flux of order $r^3$ against a smooth test, hence no distributional source. The switch is continuous and the axes are removable. Since $C\succeq0$, the floor follows directly from \eqref{eq:candidate}.

Average an arbitrary $D\in\cR$ over independent rotations of the two planes and simultaneous reflection of both planes. For these orthogonal maps $Q$, $Q^T\Omega Q=\pm\Omega$. Both constraints and the objective on each sphere are invariant. The representation
\begin{equation}\label{eq:convex}
v^TM^{-1}v=\sup_y(2v\cdot y-y^TMy)
\end{equation}
proves convexity and makes Haar averaging cost-nonincreasing. It also preserves any global operator-norm Lipschitz bound. A reflection in only one plane is not used.

The averaged normalized field has radial coefficient $1$, meridian coefficient $t(r,p)$ and a symmetric phase block $M(r,p)$ with entries $d_1,d_2,b$. Radial action removes radial cross terms; simultaneous reflection removes meridian--phase cross terms. In coordinates $x=(r\cos\vartheta\,e(\phi_1),r\sin\vartheta\,e(\phi_2))$, the meridian equation is
\[
t_\vartheta+(\cot\vartheta-\tan\vartheta)t
+\tan\vartheta\,d_1-\cot\vartheta\,d_2=0.
\]
Together with $t+d_1+d_2=3$ and $p=\cos^2\vartheta$, it gives, for almost every $r$,
\begin{equation}\label{eq:meridian}
\begin{aligned}
d_1&=3p-(3p-1)t+2pz\,t_p,\\
d_2&=3z+(3p-2)t-2pz\,t_p.
\end{aligned}
\end{equation}
More explicitly, for every $\varphi\in C_c^\infty(0,1)$ the weak equation is
\begin{equation}\label{eq:weakmeridian}
-\int_0^1t\varphi'\dd p
=\int_0^1\frac{d_1-3p+(3p-1)t}{2p(1-p)}\varphi\dd p.
\end{equation}
Product tests on charts away from the axes and radial Fubini first give this identity for almost every $r$ for each test. Choose a countable exhaustion of $(0,1)$ by compact subintervals and a countable $C^1$-dense test family on each. Removing the union of their null radial sets together with those for the coefficient bounds and algebraic constraints, then using boundedness to pass to every test, gives one common full-measure set of radii. On that set the right-hand side identifies $t_p$ as locally $L^\infty$. Thus $t$ has a locally absolutely continuous representative, $pz\,t_p$ is bounded, $t\ge e$ and $M\succeq eI$. No endpoint traces of $t$ are assumed. Radial derivatives of the tangent block vanish from the meridian equation because that block has zero radial contraction. Arbitrary radial dependence remains allowed.

\subsection{The certificate and its endpoint bridge}
Let $y=M_*^{-1}v_p$. On the interior branch set $k_1=0$, $k_2=z/B^2$. On the saturated branch set
\begin{equation}\label{eq:T}
T_1=\frac{L\rho-am}{eL},\quad T_2=\frac{L-am}{eL},\quad k_i=\frac{mT_i}{L}.
\end{equation}
Then $y=(\sqrt pT_1,\sqrt zT_2)^T$, and saturation gives $T_1\ge0$, $T_2>0$. Define
\begin{equation}\label{eq:remainders}
\begin{aligned}
R&=(v_p-My)^TM^{-1}(v_p-My),\\
S&=T_1T_2 u^T(M-eI)u,\qquad u=(\sqrt z,-\sqrt p)^T,
\end{aligned}
\end{equation}
with $S=0$ on the interior branch. Both are nonnegative for every competitor, including negative phase correlations. Inverse square completion gives the exact identity
\begin{equation}\label{eq:pointidentity}
v_p^TM^{-1}v_p-f_*=-\sum_{i=1}^2k_i(d_i-d_i^*)+R+S.
\end{equation}
The floor remainder $S$ cannot in general be omitted. On the saturated branch its coefficient follows from $pT_1+zT_2=m/L$; this converts the off-diagonal supporting plane into the diagonal one in \eqref{eq:pointidentity}.

Put $q=2pz(k_1-k_2)$ and
\begin{equation}\label{eq:Kdef}
K=(3p-1)k_1-(3p-2)k_2+q'.
\end{equation}
Actual differentiation, recorded in Appendix~\ref{app:coefficients}, gives
\begin{equation}\label{eq:Kin}
K_{\mathrm{in}}=\frac{3pz[(1-e)p+2e-1]}{B^3}.
\end{equation}
The saturated expression is a concave quadratic whose endpoint and switch values imply its nonnegativity throughout that branch. In $\cV$, $K>0$ almost everywhere and
\begin{equation}\label{eq:CK}
C_K(e,\rho):=\int_0^1K(p)\dd p>0.
\end{equation}

At a genuine switch $T_1=0$ and both definitions of $k_2$ agree. Therefore $q\in W^{1,\infty}(0,1)$ with $q(0)=q(1)=0$; $K$ itself may jump. Set $w=t-e$. Equations~\eqref{eq:meridian} show that $w$ and $pz\,w'$ are bounded, while $q/(pz)$ and $q'$ are bounded. Thus $(qw)'=q'w+qw'$ is bounded. The product has a globally absolutely continuous representative, and boundedness of $w$ forces this representative to vanish at both endpoints. Consequently
\begin{equation}\label{eq:weakibp}
-\int_0^1qw'\dd p=\int_0^1q'w\dd p
\end{equation}
without assigning endpoint values to $t$.

Substituting \eqref{eq:meridian} into \eqref{eq:pointidentity} and using \eqref{eq:weakibp} gives
\begin{equation}\label{eq:angulardeficit}
\int_0^1(v_p^TM^{-1}v_p-f_*)\dd p
=\int_0^1\{K(t-e)+R+S\}\dd p.
\end{equation}
For an unaveraged field add the nonnegative spherical Jensen gap. Let $\Delta_D(r)$ denote that full spherical-average deficit, using $D(r\theta)/\gamma$ and normalized sphere measure. Then in $\cV$, $\Delta_D(r)\ge0$ for almost every radius, and
\begin{equation}\label{eq:radialdeficit}
\sigma(D)-I=\frac{W^2}{2\gamma}\int_0^\infty r^5e^{-r^2/2}\Delta_D(r)\dd r.
\end{equation}
Here the Gaussian radius density is $r^3e^{-r^2/2}/2$, and $p$ is uniform on $(0,1)$. This proves global minimality against arbitrary competitors. Equality forces the averaged meridian to be $e$ almost everywhere. Equation~\eqref{eq:meridian} then fixes its diagonals and $R=0$ fixes its off-diagonal entry. This proves uniqueness only after averaging; no full unsymmetrized uniqueness is asserted.

\subsection{Strict failure outside the region}
If $e<1/2$ and $\rho<a/L$, both the interior branch and $K_{\mathrm{in}}<0$ hold on
\begin{equation}\label{eq:badinterval}
0<p<\min\{p_0,(1-2e)/(1-e)\}.
\end{equation}
Choose a nonzero nonnegative smooth bump $h$ supported on a compact subinterval, set $t_\delta=e+\delta h$, and define the diagonals by \eqref{eq:meridian}. On the support choose $b_\delta=\rho d_{2,\delta}\sqrt{p/z}$. The determinant of the unperturbed phase floor is
\begin{equation}\label{eq:slack}
\det(M_*-eI)=\frac pz(az-\rho B)(az+\rho B)>0.
\end{equation}
A uniform positive margin on the support and a bounded perturbation matrix supply one admissible amplitude for the whole bump. The cost there is exactly $z/d_{2,\delta}$, and its derivative at zero is $\int K_{\mathrm{in}}h<0$. Appendix~\ref{app:descent} supplies explicit uniform constants and a finite remainder bound, so this is strict feasible descent, not merely failure of a sufficient certificate. Smoothing a fixed improving field gives a regular smooth improvement. This does not solve the lower-floor optimum.

\section{Regularity and attainment}\label{sec:regularity}
Every continuous feasible field satisfies
\begin{equation}\label{eq:origin}
D(0)=\gamma I.
\end{equation}
Indeed $D(ru)u=\gamma u$ for each unit $u$ and $r>0$, and continuity permits $r\downarrow0$. If a continuous field attained $I$ in $\cV$, its group average would also attain it, forcing its meridian to equal $e<1$ at positive radii. This contradicts the limit $1$ at the origin. The obstruction occurs at a single point but restricts all continuous competitors.

\begin{lemma}[Compatible smoothing]\label{lem:smoothing}
Every $D\in\cR$ is the almost-everywhere limit of bounded smooth fields in $\cR$ with objective converging to $\sigma(D)$. If $\Lip_\op(D)\le H$, the approximants may be chosen with the same bound $H$.
\end{lemma}
\begin{proof}
Let $\kappa_\delta$ be a nonnegative smooth compactly supported radial approximate identity and $D_\delta=\kappa_\delta*D$. Convex averaging preserves the floor and upper bound, and convolution preserves zero divergence. For
\[
\Phi_\delta(r)=-\int_r^\infty s\kappa_\delta(s)\dd s
\]
we have $\nabla\Phi_\delta(z)=z\kappa_\delta(z)$. Row-wise integration by parts against $\diver D=0$ gives $\int D(x-z)z\kappa_\delta(z)\dd z=0$. Since the kernel has mean zero as a vector first moment,
\[
D_\delta(x)x=\int D(x-z)(x-z)\kappa_\delta(z)\dd z=\gamma x.
\]
The same translation coupling at two points gives $\Lip_\op(D_\delta)\le H$. Each positive scale has bounded derivatives of every order. Approximate-identity convergence and the envelope after \eqref{eq:objective} give cost convergence.
\end{proof}
An arbitrary centered anisotropic kernel is not covered. An alternative is componentwise OU smoothing, which contracts the Lipschitz bound by $e^{-s}$; Appendix~\ref{app:smoothing} records its commutators. Smoothing need not decrease the cost.

For $H>0$ let $\cR_H$ consist of globally operator-norm $H$-Lipschitz fields in $\cR$, and set
\begin{equation}\label{eq:IH}
I_H=\inf_{D\in\cR_H}\sigma(D),\qquad
\Lip_\op(D)=\sup_{x\ne y}\frac{\norm{D(x)-D(y)}_\op}{|x-y|}.
\end{equation}
Let $I_H^{\rm sm}$ be the infimum over its regular smooth subclass.

\begin{proposition}\label{prop:attainment}
For every $H>0$, $I_H$ is attained in $\cR_H$ and $I_H^{\rm sm}=I_H$. In $\cV$, $I_H>I$. At $H=0$ the only feasible field is $\gamma I$.
\end{proposition}
\begin{proof}
The identity mobility is feasible. Bounds~\eqref{eq:bounds} and equicontinuity give a locally uniformly convergent subsequence of any minimizing sequence by diagonal Arzel\`a--Ascoli compactness. The limit preserves the floor, radial action, global Lipschitz bound and distributional divergence. Dominated convergence gives convergence of objectives. Lemma~\ref{lem:smoothing} gives equality to the same-budget smooth infimum. Strictness follows from continuous nonattainment in Theorem~\ref{thm:exact}.
\end{proof}
This proves Lipschitz attainment, not smooth attainment at fixed $H$.

\section{The sharp large-budget cost}\label{sec:cost}
The origin mismatch gives a lower bound against every field in $\cR_H$. After averaging, \eqref{eq:origin} implies
\begin{equation}\label{eq:meridianlower}
t(r,p)-e\ge\max\{g-Hr/\gamma,0\}.
\end{equation}
Put $r_H=\gamma g/H$. The certificate gives
\begin{equation}\label{eq:lower}
\begin{aligned}
I_H-I&\ge\frac{W^2 C_K}{2\gamma}\int_0^{r_H}r^5(g-Hr/\gamma)e^{-r^2/2}\dd r\\
&\ge\frac{W^2}{\gamma}\frac{C_Kg r_H^6}{84}e^{-r_H^2/2}>0.
\end{aligned}
\end{equation}
The factor $1/84$ is $(1/2)\int_0^1u^5(1-u)\dd u$; the untruncated Gaussian moment $\E r^2=4$ is not an extra factor here.

For an upper bound write $N=D_*-\gamma I$. Because $Nx=0$ and $\diver N=0$, multiplication by any radial Lipschitz cutoff $q$ preserves zero divergence. Let
\begin{equation}\label{eq:patch}
D_\eta=\gamma I+q_\eta(r)N,\quad
q_\eta(r)=\begin{cases}0&r\le\eta,\\r/\eta-1&\eta<r<2\eta,\\1&r\ge2\eta.\end{cases}
\end{equation}
This convex interpolation preserves the same floor and both constraints. The candidate's ambient angular derivative satisfies
\begin{equation}\label{eq:derivativebound}
\norm{\mathrm dF(\theta)[v]}_\op\le20g|v|.
\end{equation}
Appendix~\ref{app:patch} proves this uniformly in $\rho$, including the shrinking unsaturated cap. Since $\norm{F-I}_\op\le2g$ and $q_\eta/r\le1/(2\eta)$,
\begin{equation}\label{eq:patchlip}
\Lip_\op(D_\eta)\le12\gamma g/\eta.
\end{equation}
The entire cost difference is supported in $r<2\eta$, so
\begin{equation}\label{eq:patchcost}
0\le\sigma(D_\eta)-I\le\frac{W^2}{\gamma e}\E[r^2\mathbf1_{r<2\eta}]
\le\frac{16W^2\eta^6}{3\gamma e}.
\end{equation}
The first inequality uses the integrated certificate, not pointwise domination. Choosing $\eta=12\gamma g/H$ proves a matching $H^{-6}$ upper bound. Four-dimensional small-ball volume contributes four powers, and the squared linear current contributes two. This dimensional count alone would not prove compatibility with the tensor constraints or a lower bound against arbitrary competitors; \eqref{eq:lower}--\eqref{eq:patchcost} do that work. The budget is on $D$, not on its square root.

\subsection{An attained cell coefficient}\label{sec:cell}
Fix $(e,\rho)\in\cV$ and put $\mathsf R=\diag(\rho J_2,J_2)$. Let $\cA_e$ be the symmetric globally $1$-Lipschitz fields on $\R^4$ with
\begin{equation}\label{eq:cellclass}
A\succeq eI,\qquad Ay=y,\qquad \diver A=0.
\end{equation}
The bound $A\preceq LI$ is automatic. With normalized surface measure $\dd\bar\theta$ define
\begin{equation}\label{eq:celldeficit}
\Delta_A(r)=\int_{S^3}(\mathsf R\theta)^TA(r\theta)^{-1}(\mathsf R\theta)\dd\bar\theta
-\int_0^1f_*(p)\dd p.
\end{equation}
The radius-wise certificate gives $\Delta_A(r)\ge0$; continuity extends this to every $r>0$. Define the cell energy with the angular average taken first:
\begin{equation}\label{eq:cellenergy}
\mathcal E_\infty(A)=\frac12\int_0^\infty r^5\Delta_A(r)\dd r,
\qquad C(e,\rho)=\inf_{A\in\cA_e}\mathcal E_\infty(A).
\end{equation}
This is an extended nonnegative integral, not a subtraction of divergent whole-space energies. The raw angular difference can be negative: for $A=I$, $e=3/5$, $\rho=0$, $p=9/10$, it is $1/10-5/36=-7/180$.

\begin{theorem}[Cell limit]\label{thm:cell}
For fixed parameters in \eqref{eq:params} with $(e,\rho)\in\cV$, $C(e,\rho)$ is positive, finite and attained in $\cA_e$. Moreover
\begin{equation}\label{eq:asymptotic}
I_H^{\rm sm}-I=I_H-I=\frac{W^2\gamma^5}{H^6}\{C(e,\rho)+o(1)\}
\end{equation}
as $H\to\infty$. Every locally uniform cluster point of rescaled finite-$H$ minimizers is a cell minimizer. The coefficient and its minimizing profile are not evaluated explicitly.
\end{theorem}
\begin{proof}
The normalized origin bound and compact patch give
\begin{equation}\label{eq:cellbounds}
0<\frac{C_Kg^7}{84}\le C(e,\rho)\le\frac{16(12g)^6}{3e}<\infty.
\end{equation}
For $h>0$ replace the integrand in \eqref{eq:cellenergy} by $r^5e^{-r^2/(2h^2)}\Delta_A(r)$, obtaining $\mathcal E_h$ and its minimum $c_h$. The rescaling
\begin{equation}\label{eq:rescaling}
A(y)=\gamma^{-1}D(\gamma y/H)
\end{equation}
is a bijection of the full feasible classes. Equation~\eqref{eq:radialdeficit} gives the exact identity
\begin{equation}\label{eq:exactscale}
\frac{H^6(I_H-I)}{W^2\gamma^5}=c_{H/\gamma}.
\end{equation}
Nonnegativity of $\Delta_A$ makes $c_h$ nondecreasing in $h$ and bounded above by $C$. Let $\ell=\lim_{h\to\infty}c_h$. For $h_j\to\infty$, minimizers $A_j$ exist by Proposition~\ref{prop:attainment} and scaling. Local compactness gives a subsequence converging locally uniformly to $A_\infty\in\cA_e$. The inverse floor bound implies uniform convergence of spherical deficits on bounded radial intervals. For every $R>0$,
\[
c_{h_j}\ge\frac{e^{-R^2/(2h_j^2)}}2\int_0^Rr^5\Delta_{A_j}(r)\dd r.
\]
Pass first to $j\to\infty$, then to $R\to\infty$ by monotone convergence. This gives $\mathcal E_\infty(A_\infty)\le\ell$. Therefore $C\le\mathcal E_\infty(A_\infty)\le\ell\le C$. The same argument applies to any convergent minimizing subsequence and proves the assertions.
\end{proof}
The compactness argument identifies the limit of the minima through locally uniform convergence and nonnegative radial deficits. Related variational-limit methods occur in free-material optimization~\cite{evgrafov_2610.19776v1}, but there the design, material budget and localization parameter differ; its Lipschitz state constraint is not this mobility budget. Equation~\eqref{eq:asymptotic} is a fixed-parameter statement. No endpoint-uniform error rate, unique profile, tail boundary condition or smooth cell minimizer is proved. Smoothing is used at each fixed $H$; it is not assumed to preserve finite unweighted cell energy.

\section{Additional identifying data}\label{sec:diagnostic}
Nonlinear response can reveal kinetic information invisible to linear response, as emphasized by Basu et al.~\cite{basu_etal_1410.7450v2}. Here it gives a precise ideal-data diagnostic. In the general baseline class $\diver(\pi D)=-\Gamma x\pi$, let $V_f^*p=-\diver(Dfp)$. Then
\begin{equation}\label{eq:secondkick}
\pi^{-1}(V_f^*)^2\pi=(f^T\Gamma x)^2-f^TD\Gamma f.
\end{equation}
For regular coefficients, let $p_\alpha$ denote the density after the ideal transport kick generated by $V_f^*$, with $p_0=\pi$, assuming twice differentiability at zero amplitude. Only these derivatives are used. Define the symmetric matrix $\mathsf Q$ by the \emph{normalized} second derivative
\begin{equation}\label{eq:Qdefinition}
\pi(x)^{-1}\left.\partial_\alpha^2p_\alpha(x)\right|_{\alpha=0}
=f^T\mathsf Q(x)f\qquad\text{for every }f.
\end{equation}
Thus $\partial_\alpha^2p_\alpha|_0=(V_f^*)^2\pi$; the density derivative itself is $\pi f^T\mathsf Qf$. Polarization of \eqref{eq:secondkick} gives
\begin{equation}\label{eq:Lyapunov}
\Gamma D+D\Gamma=2(\Gamma xx^T\Gamma-\mathsf Q).
\end{equation}
For eigenvalues $\gamma_i>0$ of $\Gamma$, the unique solution has entries $D_{ij}=2K_{ij}/(\gamma_i+\gamma_j)$, where $K=\Gamma xx^T\Gamma-\mathsf Q$. The reconstruction map $K\mapsto D$ has Frobenius operator norm $1/\lambda_{\min}(\Gamma)$. The quadratic Taylor coefficient of $p_\alpha/\pi$ is $f^T\mathsf Qf/2$, half the normalized derivative in \eqref{eq:secondkick}. This is not a finite-pulse or finite-sample estimation theorem with unknown baseline parameters.

Within the distinct clock family, a spontaneous fourth-order two-time statistic instead determines clock correlations; Appendix~\ref{app:clock} gives the formula and its established eigenfunction-method attribution. This moment order must not be confused with second perturbative response order. Raux, Maier and Seifert~\cite{raux_maier_seifert_2608.03619v2} likewise obtain bounds involving correlations of $A^2$, $B^2$ and $AB$. Matching coordinate covariances does not match those additional data.

\section{Scope and relation to prior work}\label{sec:scope}
The positive-floor minimum concerns the particular Gaussian, scalar-damping, radially calibrated class \eqref{eq:class}. It does not solve general nonnormal or higher-dimensional unequal-frequency minima. The low-floor optimum and the numerical cell profile remain open. A bound on spatial variation is a mathematical regularity budget, not an experimentally measured hardware price. A dimension-independent upper bound $D\preceq MI$ would independently imply $\sigma\ge\tr(-\Omega^2)/M$; collective dimension-dependent mobilities cannot evade that assumption.

The relation to nearby variational work is concrete. Cui--Tong--Zahm's mean-trace/Poincar\'e objective~\cite{cui_tong_zahm_2404.02554v2} differs from the fixed-current inverse quadratic objective. Brenier--Geshkovski's complete three-page proceedings contribution~\cite{brenier_geshkovski_ems_2026}, pp.~835--837, uses evolving phase densities and a shared symmetric divergence-free field on a torus, without requiring that field to be positive; its endpoint action and relaxed perspective action differ from \eqref{eq:objective}. A longer standalone account was not located. Movilla Miangolarra, Taghvaei and Georgiou~\cite{miangolarra_taghvaei_georgiou_2302.04401v1} optimize finite-time force protocols with fixed anisotropic fluctuations, rather than a compatible stationary mobility. Stein-based learning of stationary diffusions~\cite{bleile_lumpp_drton_2601.16597v2} provides another relevant identifiability setting, without making stationary density alone identify a generator.

These comparisons describe the inspected primary statements, not exhaustive priority clearance. Known Stein tensors, density-source response, common-noise constructions, generator-eigenfunction correlations and the Berger/Hopf split are credited where they enter. Mobility-weighted fluctuation-response identities require their own physical conventions~\cite{golestanian_2406.16761}; our observed path cost does not establish bath-resolved dissipation or equality with a hidden realization's cost.

\section{Verification and contributions}\label{sec:verification}
The inherited Lean development contains six modules and 57 named statements concerning phase-floor algebra, inverse supporting planes, coefficient signs, switching identities and pointwise local variations. A scoped continuation adds four modules and 17 accepted statements: continuity of the scalar coefficients and flux branches; zero endpoint limits of the piecewise flux; continuity at the algebraic switch; vanishing of the endpoint product with an eventually bounded factor; and a nondegenerate closed interval of negative interior coefficient with strict phase slack. The endpoint-product result assumes boundedness and does not derive it from tensor admissibility. The closed interval is not a smooth feasible variation.

The six inherited and four new modules passed an ordered Lean~4.35.0 rebuild in the scoped check, and the unchanged accepted sources were rebuilt from a separate relocated directory during manuscript preparation. The axiom union for the 74 accepted statements is exactly \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; no admitted or custom axiom occurs. An intentionally false scalar identity was rejected. Exact sources, theorem names, successful logs, dependency pins and the negative control accompany the manuscript. A relative-path runner builds all ten modules before auditing all 74 statements. Its relocated run used an existing pinned Lean/Mathlib installation; fresh-machine dependency provisioning remains untested. These checks do not extend the semantics of an algebraic expression merely because its name ends in ``Prime.''

\pending{FORMAL COVERAGE GAPS: the actual coefficient and flux derivative bridge, weak reduction, endpoint-free integration, global optimality, uniform feasible smooth variation, logarithmic benchmark, tensor smoothing, regularity cost, cell limit, response and diffusion/path-entropy theorems are not formally verified here. Their analytic proofs are separate from the accepted scalar continuity, limit, sign and local-algebra results. Failed derivative attempts and missing integration dependencies do not count as accepted coverage.}

The reproducible figures evaluate displayed formulas and distinguish feasible costs, infeasible lower comparisons and exact regions. Their quadrature and regression checks are finite numerical controls, not interval enclosures or substitutes for the analytic proofs. The cell coefficient is not estimated by fitting a cutoff profile. At $e=\rho=1/2$, even a particular safely $1$-Lipschitz patch has cell energy about $11511.37$, while the conservative lower coefficient is about $1.4155\times10^{-5}$; these are bounds and a feasible value, not a determination of $C$.

Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst-driven research workflow, developed controls, and supervised research, criticism, repair, formalization and manuscript preparation. The catalyst material was used to stimulate hypothesis generation, not as mathematical evidence; this candidate does not establish the method's effectiveness. OpenAI models contributed substantively to ideation, derivation, proof drafts, code, literature comparison, internal criticism, formalization and writing. Internal AI assessments are not external human peer review. No independent external mathematical validation is represented as having occurred.

\section*{Availability}
The accompanying review materials contain editable LaTeX, deterministic figure code and values, an exact source/version index, claim-to-evidence mapping and deferred findings. The primary literature collection identifies the precise versions read and retains each source's own licensing terms. No public deposition or submission is asserted. The accepted formal boundary and any later scoped additions must remain separate in a public release.

\appendix
\section{Observation equations and diffusion interpretation}\label{app:observations}
\subsection{Identification from full density response}
For a stationary diffusion with smooth coefficients, write $s=\pi^{-1}\diver(\pi D)$. Expanding the forward operator gives the exact product identity
\begin{equation}\label{eq:product}
\mathscr L^*(\pi h)-h\mathscr L^*\pi
=\pi\{(2s-b)\cdot\nabla h+D:\nabla^2h\}.
\end{equation}
The source of a conjugate-force impulse is $V_f^*\pi=-\diver(Df\pi)=-\pi f^Ts$. Pair the claimed response \eqref{eq:response} against compactly supported smooth tests and use the weak forward equation. At zero time it identifies $s=-\Gamma x$. Its right derivative gives $\mathscr L^\dagger x=A^Tx$ distributionally and therefore $b=Ax$. This is the source form of the established Agarwal response theory~\cite{baiesi_maes_fdt_2013}; no unbounded coordinate is silently placed in a $C_0$ generator domain. Conversely, these identities, well-posedness, and the stated source integrability close the dipole sector and yield \eqref{eq:response}.

For scalar $\Gamma=\gamma I$, the baseline identity is $\diver D-Dx=-\gamma x$. At a common Gaussian density $\pi_\lambda=N(0,\lambda I)$, source equality for every coordinate force gives
\[
\diver D-\lambda^{-1}Dx=-\gamma\lambda^{-1}x.
\]
Subtracting the two equations when $\lambda\ne1$ gives $Dx=\gamma x$ and $\diver D=0$. Full sources at this second density are essential; matching only scalar stiffness susceptibility or coordinate means would not justify the same conclusion.

\subsection{Radial controlled paths and dipole densities}
Fix a finite horizon $[0,T]$, let $S=|x|^2$ and take an energy perturbation $-U(S,t)$ with
\begin{equation}\label{eq:protocol}
U(S,t)=a_0(t)S/2+V(S,t),
\end{equation}
where $a_0\in C^1([0,T])$ and $V$ extends smoothly to a neighborhood of $[0,\infty)\times[0,T]$. Assume that, for some $R_T<\infty$, $V(S,t)=0$ for all $S\ge R_T$ and $t\in[0,T]$, and that $\sup_{S\ge0,\,0\le t\le T}|\partial_S^j\partial_t^kV(S,t)|<\infty$ for every pair of nonnegative integers $j,k$. These conditions are uniform in time, including at $S=0$. In the regular class \eqref{eq:class}, the controlled drift is $\alpha(S,t)x+\Omega x$, where $\alpha=-\gamma+2\gamma U_S$. The coefficients are uniformly elliptic and globally Lipschitz with linear growth. It\^o's formula gives
\begin{equation}\label{eq:radialSDE}
\dd S=\{2\gamma(4-S)+4\gamma S U_S\}\dd t+\sqrt{8\gamma S}\dd\beta_t.
\end{equation}
The one-dimensional square-root diffusion has pathwise uniqueness with this locally Lipschitz, linear-growth drift. Its law therefore agrees with that of the controlled OU comparator from every common initial radius. This is equality of the complete radial path law, not of angular or joint-coordinate trajectories. The sum of coordinate quadratic variations is exactly $8\gamma t$.

For the full density statement put $N=D-\gamma I$. Then $Nx=0$, $\diver N=0$ and $\tr N=0$. The difference between the two forward diffusion operators is $N:\nabla^2$, which annihilates radial densities $A(S)$ and dipole densities $B(S)\cdot x$. In dimension $n$ their common equations are
\begin{equation}\label{eq:radialforward}
\partial_t A=4\gamma SA''+(2\gamma n-2\alpha S)A'
-(n\alpha+2S\alpha')A
\end{equation}
and
\begin{equation}\label{eq:dipoleforward}
\begin{aligned}
\partial_t B={}&4\gamma SB''+[2\gamma(n+2)-2\alpha S]B'\\
&-[(n+1)\alpha+2S\alpha']B+\Omega B.
\end{aligned}
\end{equation}
An infinitesimal coordinate force contributes $-2\gamma A'f$ to the last equation. The sign of $\Omega B$ is positive. In a rotating frame the OU evolution preserves spherical-harmonic sectors, so its response stays in this dipole sector. Uniqueness of the uniformly elliptic forward evolution identifies it with the response for $D$.

This is an evolution statement, not only agreement on polynomials. For bounded force histories, the drift perturbation $Df$ has bounded Girsanov control $D^{1/2}f/\sqrt2$ because of \eqref{eq:bounds}. Differentiating the exponential at zero gives the signed first variation in total variation. The smooth linear-growth class and common Gaussian initial density supply the regularity and integrability for the corresponding forward solution. Complete radial-driven single-time densities and first-order coordinate density responses agree. Nonradial potentials, higher-order coordinate responses and full joint controlled paths are not included.

\subsection{The all-even entropy convention}
For a regular member, $\pi^{-1}\diver(\pi D)=-\gamma x$ and the irreversible current velocity is $\Omega x$. The covariance convention $2D\dd t$ gives the factor $1/4$ in \eqref{eq:kl}. For a sufficiently small interval $\Delta$,
\[
\E\exp\!\left(\int_0^\Delta (\Omega X_t)^TD^{-1}(\Omega X_t)\dd t\right)
\le\E_\pi e^{\Delta W^2|X|^2/(\gamma e)}<\infty.
\]
Jensen's inequality in time and stationarity give the bound. The corresponding nonnegative local-martingale density has expectation one on each such stationary segment. Its conditional expectation given the segment's start is at most one, and its mean is one, so it equals one almost surely. Iterated conditioning proves the finite-horizon result. This is compatible with the sufficient conditions in Da Costa--Pavliotis, Proposition~4.3 and Theorems~4.1--4.2 of the saved version~\cite{da_costa_pavliotis_2212.05125v3}. Neither arbitrary-parameter Gaussian exponential integrability nor a process for every measurable algebraic field is needed.

\section{Coefficient derivatives and signs}\label{app:coefficients}
On the interior branch, $B'=-a$ and direct differentiation gives
\begin{equation}\label{eq:interiorderivative}
k_2'=-B^{-2}+2azB^{-3},\qquad k_1'=0.
\end{equation}
On the saturated branch, $m'=\rho-1$ and $T_i'=a(1-\rho)/(eL)$, hence
\begin{equation}\label{eq:satderivatives}
\begin{aligned}
k_1'&=\frac{a(1-\rho)m+(L\rho-am)(\rho-1)}{eL^2},\\
k_2'&=\frac{a(1-\rho)m+(L-am)(\rho-1)}{eL^2}.
\end{aligned}
\end{equation}
The denominators are bounded away from zero for fixed $e>0$. At a genuine switch $B(p_0)=e/(1-\rho)$, $T_1(p_0)=0$, and the two $k_2$ values agree. This establishes continuity of the flux $q$ and the absence of an interface delta in its weak derivative. It does not establish continuity of $K$.

Substitution in \eqref{eq:Kdef} gives \eqref{eq:Kin} and
\begin{equation}\label{eq:Ksat}
\begin{aligned}
eL^2K_{\rm sat}={}&3(3e-4)(1-\rho)^2p^2\\
&+3\{L\rho^2+2(3e-4)\rho+5-4e\}p\\
&+L\rho-a.
\end{aligned}
\end{equation}
This is concave in $p$. Its relevant values are
\begin{equation}\label{eq:Kendpoints}
\begin{aligned}
K_{\rm sat}(0)&=\frac{L\rho-a}{eL^2},\\
K_{\rm sat}(1)&=\frac{\rho\{a(1-\rho)+e\}}{eL^2},\\
K_{\rm sat}(p_0)&=\frac{\rho(a-L\rho)}{3e(1-e)^2L}
\quad(0<\rho<a/L).
\end{aligned}
\end{equation}
For $\rho\ge a/L$ the whole interval is saturated and its endpoint values prove nonnegativity, with strict positivity almost everywhere. For $0<\rho<a/L$ the switch and right endpoint values prove positivity on the saturated interval. The interior is nonnegative when $e\ge1/2$, and positive almost everywhere there. At $\rho=0$ the saturated interval has measure zero; $e=1/2$ still gives strict interior positivity. At $\rho=1$, $K=1/L^2$. These cases justify \eqref{eq:CK}, including boundary parameters. For the benchmark,
\[
C_K(1/2,1/2)=\frac{155}{144}-\frac43\log2\simeq0.1521926481.
\]
The scalar identities and signs are part of the inherited formal record. The scoped continuation additionally proves scalar continuity, switch and endpoint limits, and a negative closed interval. Identifying named derivative expressions with actual derivatives and integrating the weak identity still require the analytic steps above.

\section{A uniform finite descent amplitude}\label{app:descent}
Choose $0<\alpha<\beta$ strictly inside \eqref{eq:badinterval}, let $c_0=(\alpha+\beta)/2$, $w_0=(\beta-\alpha)/2$, $s=(p-c_0)/w_0$, and define
\[
h(p)=\begin{cases}\exp(1-(1-s^2)^{-1}),&|s|<1,\\0,&|s|\ge1.\end{cases}
\]
This is a smooth flat bump with $\norm h_\infty=1$ and $\norm{h'}_\infty\le8/(\mathrm e w_0)$, where $\mathrm e=\exp(1)$ is distinct from the mobility ratio $e$. Write
\begin{equation}\label{eq:directions}
U=-(3p-1)h+2pz h',\qquad V=(3p-2)h-2pz h'.
\end{equation}
Then the phase perturbation is
\[
P=\begin{pmatrix}U&\rho V\sqrt{p/z}\\\rho V\sqrt{p/z}&V\end{pmatrix}.
\]
Define the positive constants
\begin{equation}\label{eq:marginconstants}
\begin{aligned}
m_0={}&\frac{\alpha}{a(1-\alpha)}
[a(1-\rho)(1-\beta)-\rho e]\\
&\hspace{2.5em}\cdot[a(1-\beta)+\rho e],\\
D_0={}&2+\frac4{\mathrm e w_0},\qquad
C_0=D_0\sqrt{2+\frac{2\rho^2\beta}{1-\beta}}.
\end{aligned}
\end{equation}
The determinant in \eqref{eq:slack} is at least $am_0$ on the support, and $\tr(M_*-eI)=a$. Thus $\lambda_{\min}(M_*-eI)\ge m_0$ there. Also $\norm P_\op\le\norm P_F\le C_0$. Every $0\le\delta\le m_0/(2C_0)$ preserves the phase floor uniformly; $t_\delta\ge e$ preserves the meridian floor. The tensor is unchanged outside the compact support, so no axis or interface source is introduced.

The exact angular cost difference on that support is
\begin{equation}\label{eq:descentremainder}
\begin{aligned}
J(\delta)-J(0)&=-\delta A_h+\delta^2R_\delta,\\
A_h&=-\int_\alpha^\beta K_{\rm in}h\dd p>0,\\
R_\delta&=\int_\alpha^\beta\frac{zV^2}{B^2(B+\delta V)}\dd p\ge0.
\end{aligned}
\end{equation}
Dominated difference quotients are bounded by $z|V|/e^2$. Compact integration by parts with \eqref{eq:interiorderivative} identifies the derivative with $-A_h$. For fully explicit bounds let
\begin{equation}\label{eq:A0R0}
\begin{aligned}
\kappa&=\frac{3\alpha(1-\beta)[(1-2e)-(1-e)\beta]}{L^3},\\
A_0&=\kappa w_0\exp(-1/3),\qquad
R_0=\frac{(\beta-\alpha)D_0^2}{e^3}.
\end{aligned}
\end{equation}
Then $A_h\ge A_0>0$ and $R_\delta\le R_0$. Consequently each
\[
0<\delta\le\min\{m_0/(2C_0),A_0/(2R_0)\}
\]
is feasible and satisfies $J(\delta)-J(0)\le-A_0\delta/2<0$. Multiply by $4W^2/\gamma$ for the physical objective. This conservative analytic amplitude, rather than a larger numerically successful trial, certifies finite descent.

\section{Smoothing and the compact repair}\label{app:smoothing}
For bounded $D$, componentwise OU smoothing is
\[
\begin{gathered} P_sD(x)=\E[D(q_sx+\sqrt{1-q_s^2}Z)],\\ q_s=e^{-s},\qquad Z\sim N(0,I).\end{gathered}
\]
Let $\delta D=\diver D-Dx$. Gaussian integration by parts yields the distributional commutators
\begin{equation}\label{eq:OUcommutators}
\diver(P_sD)=q_sP_s(\diver D),\qquad
\delta(P_sD)=q_s^{-1}P_s(\delta D).
\end{equation}
For $D\in\cR$ the first identity gives zero divergence and the second gives $\delta(P_sD)=-\gamma x$, hence radial action. The floor survives convex averaging. Coupling the same $Z$ at $x$ and $y$ gives $\Lip_\op(P_sD)\le q_s\Lip_\op(D)$ without a dimension-dependent conversion of matrix norms. This is an alternative proof of Lemma~\ref{lem:smoothing}; it is not a monotonicity statement for the objective.

\subsection{The ambient derivative bound}\label{app:patch}
For a unit-sphere tangent vector $v$,
\[
\begin{gathered}|\dd p[v]|\le2\sqrt{pz}|v|,\qquad \norm{U_\theta}_\op\le1,\\ \norm{\dd U_\theta[v]}_\op\le|v|,\qquad \norm C_\op\le2.\end{gathered}
\]
In the interior $c'=\rho e/(az^2)$ and $az(1-\rho)\ge e\rho$. The two embedded phase vectors $u_i$ satisfy
\[
\norm{u_1u_2^T+u_2u_1^T}_\op=\sqrt{pz}.
\]
Thus the contribution from $c'$ is bounded by
\[
a|c'\dd p[v]|\sqrt{pz}\le\frac{2\rho ep}{z}|v|\le2a|v|.
\]
It is zero for $\rho=0$ and on the saturated branch. The two $U$ derivatives contribute at most $4a|v|$, and the radial projector contributes at most $2g|v|$. Their sum is $20g|v|$. Continuity at the switch and removable axis singularities extend the estimate in the weak Lipschitz sense. A bound on $c'$ alone would spuriously diverge as $\rho\downarrow0$.

For the patch \eqref{eq:patch}, $|q_\eta'|\le1/\eta$ and $q_\eta/r\le1/(2\eta)$. Its directional derivative is bounded by
\[
\frac{2\gamma g}{\eta}|v_{\rm rad}|+
\frac{10\gamma g}{\eta}|v_{\rm tan}|
\le\frac{12\gamma g}{\eta}|v|.
\]
It is continuous at both radial joins and constant near zero. Integration along line segments proves the global operator-norm Lipschitz bound \eqref{eq:patchlip}. Smoothing this patch at a sufficiently small scale after fixing $H$ gives smooth same-budget recovery fields. A fixed positive smoothing scale is not sent through the $H\to\infty$ limit.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figureC1_feasible_repair.pdf}
\caption{A specified feasible origin repair at $e=\rho=1/2$, $\gamma=1$, $W=2$. The meridian changes from its forced origin value $1$ to $e$. The normalized excess approaches the evaluated unit-scale patch energy $B_{\rm patch}\simeq0.2467286$, with $\sigma(D_\eta)-I=(W^2/\gamma)\eta^6B(\eta)$. This is a nonoptimal recovery construction, not a computation of the cell coefficient $C$ or its minimizing profile.}\label{fig:patch}
\end{figure}
\section{Supporting observations}\label{app:examples}
\subsection{The equal-frequency calibrated precursor}
In $n=2m$ dimensions with $\Omega=\omega J$, the radially calibrated class has tangent trace $(n-1)\gamma$ and upper eigenvalue $L_n=(n-1)\gamma-(n-2)\varepsilon$. Since $Jx$ is tangent,
\[
\sigma(D)\ge n\omega^2/L_n.
\]
The homogeneous field
\[
\begin{gathered}D_*^{(n)}=\gamma P_r+L_nP_J+\varepsilon(I-P_r-P_J),\\ P_r=xx^T/|x|^2,\quad P_J=(Jx)(Jx)^T/|x|^2\end{gathered}
\]
satisfies the radial and divergence constraints and attains this algebraic value. Here $P_J$ projects onto the Hopf fiber and $I-P_r-P_J$ onto the horizontal subspace. The angular cometric is the standard Berger deformation, up to the factor $\varepsilon$, with fiber parameter $\lambda^2=L_n/\varepsilon$. This geometric decomposition and its horizontal/fiber diffusion generator are described by Baudoin, Demni and Wang~\cite{baudoin_demni_wang_2212.07483v2}, \S5.1.4, equation~(5.1.11) and Theorem~5.1.21, printed pp.~132--133. We credit that established geometry, not the entropy optimum above or the unequal-frequency theorem, to this source. A smooth same-floor approximating family is
\[
D_\eta^{(n)}=\gamma I+(\gamma-\varepsilon)
\frac{(n-1)(Jx)(Jx)^T+xx^T-|x|^2I}{|x|^2+\eta^2}.
\]
For $n=2$ this is $\gamma I$; for $n\ge4$ the homogeneous optimizer has an origin discontinuity. The bound $L_n$ grows with dimension. No dimension-independent local-resource construction follows. This precursor and the four-dimensional unequal-frequency theorem have compatible normalization, but the latter requires its own angular certificate.

\subsection{Clock correlations and a quadratic readout}\label{app:clock}
For the separate clock family, partition $x$ into planar blocks and let $U(x)$ have columns $J_2x_i$. Fix $\varepsilon_i,a_i>0$, $\gamma_i=\varepsilon_i+a_i$, and a positive semidefinite matrix $Q$ with diagonal $a_i$. Set
\[
D_Q=\diag(\varepsilon_iI_2)+UQU^T,\qquad
b_i=(-\gamma_iI_2+\omega_iJ_2)x_i.
\]
The generator is
\[
\begin{aligned}\mathscr L_Q={}&\sum_i\varepsilon_i(\Delta_i-x_i\cdot\nabla_i)\\ &+\sum_{ij}Q_{ij}G_iG_j+\sum_i\omega_iG_i,\\ G_i={}&(J_2x_i)\cdot\nabla_i.\end{aligned}
\]
It has product Gaussian stationarity and the same coordinate covariance and first-order density response for every $Q$. The generator restricted to one block depends only on $Q_{ii}$. Its entire passive block-path law is therefore unchanged. For a potential depending on that block alone, the retained block of the force $D_Q\nabla V_i$ also depends only on $D_{ii}$, giving controlled equivalence for that one retained block under the usual well-posedness assumptions. Simultaneous multiblock controls and equivalence with Gaussian OU joint paths are not claimed. Common and correlated phase noise have established precedents~\cite{clock_nakao_2007_prl}.

Let $z_i=x_{i,1}+\mathrm i x_{i,2}$ and $F_{ij}=z_i\overline z_j$, $i\ne j$. Then
\[
\mathscr L_QF_{ij}=\lambda_{ij}F_{ij},\qquad
\lambda_{ij}=-\gamma_i-\gamma_j+2Q_{ij}
+\mathrm i(\omega_i-\omega_j).
\]
Both off-diagonal generator terms contribute to $2Q_{ij}$. Stationary independence gives $\E|F_{ij}|^2=4$, so
\[
K_{ij}(t):=\E[F_{ij}(X_t)\overline{F_{ij}(X_0)}]=4e^{\lambda_{ij}t}.
\]
Thus $Q_{ij}$ is reconstructed from the real logarithmic slope when the $\gamma_i$ are known. This is a model-specific specialization of the generator-eigenfunction correlation method of P\'erez-Cervera et al.~\cite{clock_perez_cervera_2303.03198}, not a new general fourth-order inference principle. Exact nonzero-lag data also determine that slope; finite-sample stability is not asserted. The sum of individual block path entropies is not a justified lower bound on the joint rate without additional independence structure.

\section{Evidence boundaries}\label{app:evidence}
The main variational results are analytic statements. The inherited formal modules are FloorSupport (9 statements), CoefficientSigns (11), SwitchCertificate (10), GlobalCoefficient (7), CandidateCertificate (10), and VariationCertificate (10). Their theorem inventory and source hashes are retained separately. The accepted continuation has C165ScalarContinuity (8 statements), C165FluxLimits (5), C165NegativeInterval (1), and C165AnalyticRegressions (3), for 17 new statements. It formalizes the scoped limits and negative interval described in Section~\ref{sec:verification}, not the integrated theorem. These modules cover finite-dimensional floor constraints, inverse costs, supporting planes, coefficient signs, switch algebra and pointwise perturbation openness. A pointwise feasible radius is not the uniform support radius in Appendix~\ref{app:descent}; a symbol named ``Prime'' is not an actual derivative theorem.

The accompanying source index records 19 distinct primary full-text PDFs, exact versions and hashes, and the portions inspected. The complete Brenier--Geshkovski proceedings contribution was read, not all 90 pages of the workshop volume. No longer standalone manuscript was found. The mathematical lineage includes earlier corrected and deferred branches; its original archives are preserved unchanged. The distinct uncalibrated free-boundary problem, nonnormal bounds and upper-susceptibility singular branch are not silently merged into Theorems~\ref{thm:exact} and~\ref{thm:cell}.

\balance
\begingroup
\raggedright
\interlinepenalty=10000
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{19}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Cui et~al.(2025)Cui, Tong, and Zahm]{cui_tong_zahm_2404.02554v2}
Tiangang Cui, Xin Tong, and Olivier Zahm.
\newblock {Optimal Riemannian metric for Poincar{\'e} inequalities and how to
  ideally precondition Langevin dynamics}, 2025.
\newblock URL \url{https://arxiv.org/abs/2404.02554v2}.
\newblock arXiv:2404.02554v2, 13 March 2025; PDF dated 14 March 2025.

\bibitem[Brenier(2026)]{brenier_geshkovski_ems_2026}
Yann Brenier.
\newblock {Optimal incompressible collective diffusion: a relaxation approach}.
\newblock In \emph{Flows on Measure Spaces and Applications in Machine
  Learning}, volume~23 of \emph{Oberwolfach Reports}, pages 835--837. 2026.
\newblock \doi{10.4171/OWR/2026/13}.
\newblock URL \url{https://ems.press/journals/owr/articles/14299914}.
\newblock Contribution identified as joint work with Borjan Geshkovski;
  complete proceedings pp. 795--884.

\bibitem[Mijoule et~al.(2023)Mijoule, Rai{\v c}, Reinert, and
  Swan]{mijoule_raic_reinert_swan_2101.05079v2}
Guillaume Mijoule, Martin Rai{\v c}, Gesine Reinert, and Yvik Swan.
\newblock {Stein's density method for multivariate continuous distributions}.
\newblock \emph{Electronic Journal of Probability}, 28:\penalty0 59, 2023.
\newblock \doi{10.1214/22-EJP883}.
\newblock URL \url{https://arxiv.org/abs/2101.05079v2}.

\bibitem[Nakao et~al.(2007)Nakao, Arai, and Kawamura]{clock_nakao_2007_prl}
Hiroya Nakao, Kensuke Arai, and Yoji Kawamura.
\newblock {Noise-Induced Synchronization and Clustering in Ensembles of
  Uncoupled Limit-Cycle Oscillators}.
\newblock \emph{Physical Review Letters}, 98:\penalty0 184101, 2007.
\newblock \doi{10.1103/PhysRevLett.98.184101}.
\newblock URL
  \url{https://www.k.sc.e.titech.ac.jp/members_personal/nakao/papers/PhysRevLett_98_184101.pdf}.

\bibitem[P{\'e}rez-Cervera et~al.(2023)P{\'e}rez-Cervera, Gutkin, Thomas, and
  Lindner]{clock_perez_cervera_2303.03198}
Alberto P{\'e}rez-Cervera, Boris Gutkin, Peter~J. Thomas, and Benjamin Lindner.
\newblock {A Universal Description of Stochastic Oscillators}.
\newblock \emph{Proceedings of the National Academy of Sciences}, 120:\penalty0
  e2303222120, 2023.
\newblock \doi{10.1073/pnas.2303222120}.
\newblock URL \url{https://arxiv.org/abs/2303.03198}.

\bibitem[Seara et~al.(2021)Seara, Machta, and
  Murrell]{seara_machta_murrell_1911.10696v3}
Daniel~S. Seara, Benjamin~B. Machta, and Michael~P. Murrell.
\newblock {Irreversibility in dynamical phases and transitions}.
\newblock \emph{Nature Communications}, 12:\penalty0 392, 2021.
\newblock \doi{10.1038/s41467-020-20281-2}.
\newblock URL \url{https://arxiv.org/abs/1911.10696v3}.

\bibitem[Gnesotto et~al.(2020)Gnesotto, Gradziuk, Ronceray, and
  Broedersz]{gnesotto_etal_nature_2020}
Federico~S. Gnesotto, Grzegorz Gradziuk, Pierre Ronceray, and Chase~P.
  Broedersz.
\newblock {Learning the non-equilibrium dynamics of Brownian movies}.
\newblock \emph{Nature Communications}, 11:\penalty0 5378, 2020.
\newblock \doi{10.1038/s41467-020-18796-9}.
\newblock URL
  \url{https://epub.ub.uni-muenchen.de/75117/1/s41467-020-18796-9.pdf}.

\bibitem[Lucente et~al.(2022)Lucente, Baldassarri, Puglisi, Vulpiani, and
  Viale]{lucente_etal_2205.08961v1}
Dario Lucente, Andrea Baldassarri, Andrea Puglisi, Angelo Vulpiani, and
  Massimiliano Viale.
\newblock {Inference in non-equilibrium systems from incomplete information:
  the case of linear systems and its pitfalls}.
\newblock \emph{Physical Review Research}, 4:\penalty0 043103, 2022.
\newblock \doi{10.1103/PhysRevResearch.4.043103}.
\newblock URL \url{https://arxiv.org/abs/2205.08961v1}.

\bibitem[{Anonymous}(2026)]{anonymous_fixed_correlations_1.0.0}
{Anonymous}.
\newblock {Fixed time-asymmetric correlations with arbitrarily weak
  dissipation}, 2026.
\newblock URL \url{https://doi.org/10.5281/zenodo.23721112}.
\newblock Version 1.0.0-candidate; unrefereed, AI-assisted candidate.

\bibitem[Baiesi and Maes(2013)]{baiesi_maes_fdt_2013}
Marco Baiesi and Christian Maes.
\newblock {An update on nonequilibrium linear response}.
\newblock \emph{New Journal of Physics}, 15:\penalty0 013004, 2013.
\newblock \doi{10.1088/1367-2630/15/1/013004}.
\newblock URL \url{https://www3.pd.infn.it/~baiesi/papers/fdt-1.pdf}.

\bibitem[Costa and Pavliotis(2023)]{da_costa_pavliotis_2212.05125v3}
Lancelot~Da Costa and Grigorios~A. Pavliotis.
\newblock {The entropy production of stationary diffusions}, 2023.
\newblock URL \url{https://arxiv.org/abs/2212.05125v3}.
\newblock arXiv:2212.05125v3, 16 June 2023; PDF dated 19 June 2023.

\bibitem[Heil et~al.(2016)Heil, Moroianu, and
  Semmelmann]{heil_moroianu_semmelmann_2016jgp}
Konstantin Heil, Andrei Moroianu, and Uwe Semmelmann.
\newblock {Killing and conformal Killing tensors}.
\newblock \emph{Journal of Geometry and Physics}, 106:\penalty0 383--400, 2016.
\newblock \doi{10.1016/j.geomphys.2016.04.014}.
\newblock URL \url{https://moroianu.perso.math.cnrs.fr/tex/2016jgp.pdf}.

\bibitem[Evgrafov(2026)]{evgrafov_2610.19776v1}
Anton Evgrafov.
\newblock {Free-Material Optimization in a Peridynamic World}, 2026.
\newblock URL \url{https://arxiv.org/abs/2610.19776v1}.
\newblock arXiv:2610.19776v1, 14 October 2026.

\bibitem[Basu et~al.(2015)Basu, Kr{\"u}ger, Lazarescu, and
  Maes]{basu_etal_1410.7450v2}
Urna Basu, Matthias Kr{\"u}ger, Alexandre Lazarescu, and Christian Maes.
\newblock {Frenetic aspects of second order response}.
\newblock \emph{Physical Chemistry Chemical Physics}, 17:\penalty0 6653, 2015.
\newblock \doi{10.1039/C4CP04977B}.
\newblock URL \url{https://arxiv.org/abs/1410.7450v2}.

\bibitem[Raux et~al.(2026)Raux, Maier, and
  Seifert]{raux_maier_seifert_2608.03619v2}
Paul Raux, Alexander~M. Maier, and Udo Seifert.
\newblock {Lower bounds on entropy production from dynamical correlation
  functions}, 2026.
\newblock URL \url{https://arxiv.org/abs/2608.03619v2}.
\newblock arXiv:2608.03619v2, 12 October 2026; PDF dated 14 October 2026.

\bibitem[Miangolarra et~al.(2023)Miangolarra, Taghvaei, and
  Georgiou]{miangolarra_taghvaei_georgiou_2302.04401v1}
Olga~Movilla Miangolarra, Amirhossein Taghvaei, and Tryphon~T. Georgiou.
\newblock {Minimal entropy production in the presence of anisotropic
  fluctuations}, 2023.
\newblock URL \url{https://arxiv.org/abs/2302.04401v1}.
\newblock arXiv:2302.04401v1, 9 February 2023.

\bibitem[Bleile et~al.(2026)Bleile, Lumpp, and
  Drton]{bleile_lumpp_drton_2601.16597v2}
Fabian Bleile, Sarah Lumpp, and Mathias Drton.
\newblock {Efficient Learning of Stationary Diffusions with Stein-type
  Discrepancies}, 2026.
\newblock URL \url{https://arxiv.org/abs/2601.16597v2}.
\newblock arXiv:2601.16597v2, 29 January 2026.

\bibitem[Golestanian(2025)]{golestanian_2406.16761}
Ramin Golestanian.
\newblock {Hydrodynamically consistent many-body Harada-Sasa relation}, 2025.
\newblock URL \url{https://arxiv.org/abs/2406.16761v3}.
\newblock arXiv:2406.16761v3, 1 May 2025; PDF dated 2 May 2025.

\bibitem[Baudoin et~al.(2023)Baudoin, Demni, and
  Wang]{baudoin_demni_wang_2212.07483v2}
Fabrice Baudoin, Nizar Demni, and Jing Wang.
\newblock {Stochastic areas, Horizontal Brownian Motions, and Hypoelliptic Heat
  Kernels}, 2023.
\newblock URL \url{https://arxiv.org/abs/2212.07483v2}.
\newblock arXiv:2212.07483v2; Section 5.1.4, pp. 132--133.

\end{thebibliography}
\endgroup
\end{document}